\documentclass[a4paper,11pt]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[hmargin=25mm,vmargin=24mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,microtype,needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,decorations.pathreplacing}
\usepackage[font=small,labelfont=bf,skip=6pt]{caption}
\usepackage[title]{appendix}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Tight bounds on the sensitivity of BWT runs under string reversal},
  pdfauthor={Shunsuke Inenaga},
  pdfkeywords={Burrows--Wheeler transform, string reversal, sensitivity, suffixient sets}
}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\newtheorem{corollary}{Corollary}

\newcommand{\BWT}{\operatorname{BWT}}
\newcommand{\runs}{\operatorname{runs}}
\newcommand{\MS}{\mathrm{MS}_{\mathrm{rev}}}
\newcommand{\AS}{\mathrm{AS}_{\mathrm{rev}}}
\newcommand{\R}{^{\mathrm{R}}}
\newcommand{\bb}[1]{\mathtt{#1}}
\newcommand{\term}[1]{\emph{#1}}
\newcommand{\lf}{\operatorname{LF}}

\definecolor{ink}{gray}{0.10}
\definecolor{teal}{HTML}{006058}
\definecolor{rust}{HTML}{973A16}
\definecolor{rulegray}{gray}{0.45}
\newcommand{\hl}[1]{{\boldmath$#1$}}
\newcommand{\dg}[1]{{\small\bfseries #1}}
\tikzset{edge/.style={line width=.75pt,ink!75},axis/.style={-Latex,ink!80,line width=.6pt},
   pt/.style={circle,draw=ink,fill=white,minimum size=6.8mm,inner sep=1pt},
   key/.style={draw=teal,fill=teal!9,thick,text=teal},
   alt/.style={draw=rust,fill=rust!7,thick,text=rust},
   el/.style={fill=white,inner sep=1.4pt,font=\small},
   cell/.style={draw=rulegray!65,minimum width=6mm,minimum height=6.4mm,inner sep=0pt},
   every picture/.style={line cap=round,line join=round,font=\small}}

\title{\vspace{-\baselineskip}Tight bounds on the sensitivity\\of BWT runs under string reversal}
\author{Shunsuke Inenaga\\[3pt]
  \normalsize Department of Informatics, Kyushu University, Japan}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Let $r(T)$ denote the number of runs in the Burrows--Wheeler transform (BWT)
of a string $T$ of length $n$, and let $T\R$ denote the reversal of $T$.
Kempa and Kociumaka [Commun. ACM, 2022] showed that $r(T\R)/r(T)=O(\log^2 n)$
when $T$ ends in a unique end-marker smaller than all other characters. A result of Fici et~al.\ [OASIcs, 2025]
implies the same bound for arbitrary strings.
In this paper, we improve the upper bound to $O(\log n)$ for all strings.
This answers an open question of Bannai et~al.\ [CPM 2026] and matches
the lower bound of Giuliani et~al.\ [SOFSEM 2021] for binary strings.
Their construction has $r(T)=4$. We show that the ratio can be
$\Theta(\log n)$ even for binary strings with $r(T)=\Theta(\sqrt n)$.

For strings $T$ with such an end-marker, we prove the stronger bound
$r(T)=O(\chi(T)\log n)$, where $\chi(T)$ is the size of a smallest suffixient
set for $T$. This answers an open question of Fujimaru et~al.\ [Theor. Comput. Sci., 2026].
The bound is tight for every sufficiently large length even when $\chi(T)=3$.

Over unrestricted alphabets, we also give tight bounds on the multiplicative
and additive sensitivities of $r$ under reversal in terms of $n$ and $r(T)$.
In particular, the maximum increase in the number of BWT runs over all
strings of length $n$ is $n-\Theta(n/\log n)$.
\end{abstract}

\section{Introduction}
Let $T$ be a string of length $n\ge 1$ over an ordered alphabet and let $T\R$
denote its reversal. The Burrows--Wheeler transform $\BWT(T)$ is the last column
of the matrix of all $n$ cyclic rotations of $T$ in lexicographic order, including
repeated rotations. Let $r(T)$ denote the number of \term{runs}, i.e., maximal
substrings of identical characters, in $\BWT(T)$. We do not merge the first and last runs.

How much can $r(T)$ increase when we reverse $T$?
We show that $r(T\R)/r(T)=O(\log n)$ and that this bound is tight even for
binary strings. Over unrestricted alphabets, the maximum difference
$r(T\R)-r(T)$ is $n-\Theta(n/\log n)$.
We also give tight bounds on both quantities for each initial number of runs.

Our results also apply to $T=U\$$, where $\$$ is a unique end-marker smaller
than all other characters and $n=|U|+1$. Since rotations have the same BWT,
$r((U\$)\R)=r(\$U\R)=r(U\R\$)$. Thus we may keep $\$$ at the end when reversing $U$.
We use $\log n=\log_2 n$.

\paragraph{The logarithmic bound.}
For $T=U\$$, Kempa and Kociumaka~\cite[Corollary~3.11]{kk}
showed that $r(T\R)/r(T)=O(\log^2 n)$. For arbitrary $T$, the same bound follows
from Fici et~al.~\cite[Theorem~12]{fic}. Giuliani et~al.~\cite{giu} proved an
$\Omega(\log n)$ lower bound and left open the problem of closing the gap.
Bannai et~al.~\cite[Section~6]{ban} asked whether $r(T\R)/r(T)=O(\log n)$.
Theorem~\ref{th:rev} answers this question in the affirmative.

\paragraph{Lower bounds for binary strings.}
Both earlier constructions in Table~\ref{tab:ratio} start with $O(1)$ runs.
With an end-marker, we attain a logarithmic ratio for every sufficiently
large $n$ starting with just three runs. This is the minimum possible
since reversal preserves $r(T)$ for $r(T)<3$.

We also attain a logarithmic ratio with $\Theta(\sqrt n)$ initial runs, both
with and without the end-marker. For these strings, a single edit can increase
the number of runs by at most a constant factor since
$\log n/\log r(T)=O(1)$~\cite{ine}.

\begin{table}[!htb]
\centering
\caption{Lower-bound instances with $r(T\R)/r(T)=\Theta(\log n)$. In each row $U$ is binary and $n=|T|$.}\label{tab:ratio}
\small
\renewcommand{\arraystretch}{1.13}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lcccl@{}}
\toprule
Construction & Input $T$ & $r(T)$ & $r(T\R)$ & Lengths $n$\\
\midrule
Giuliani et~al.~\cite{giu} & $U$ & $4$ & $\Theta(\log n)$ & Infinitely many\\
Bannai et~al.~\cite{ban} & $U\$$ & $O(1)$ & $\Theta(\log n)$ & Infinitely many\\
\midrule
Theorem~\ref{th:chi} & $U\R\$$ & $3$ & $\Theta(\log n)$ & All sufficiently large\\
Proposition~\ref{prop:bin} & $U$ and $U\$$ & $\Theta(\sqrt n)$ & $\Theta(\sqrt n\log n)$ & Infinitely many\\
\bottomrule
\end{tabular*}
\end{table}

\paragraph{Multiplicative sensitivity.}
How does the maximum ratio depend on the initial number of runs?
For each feasible pair $(n,r)$, we define the \term{multiplicative sensitivity}
of $r$ under reversal by
\[
   \MS(n,r)=\max_{|T|=n,\ r(T)=r}\frac{r(T\R)}{r},
\]
where the alphabet may grow with $n$. Since $r(T\R)\le n$, the ratio is at most $n/r$.

\begin{theorem}[Multiplicative sensitivity]\label{th:rev}
For every string $T$ of length $n\ge2$, we have $r(T\R)=O(r(T)\log n)$.
This bound is tight. Over unrestricted alphabets, for every sufficiently large $n$,
\[
 \MS(n,r)=\Theta\!\left(\min\left\{\log n,\frac nr\right\}\right)
 \qquad (3\le r\le n).
\]
For $r<3$, reversal preserves the number of runs.
For any fixed $\varepsilon>0$ and sufficiently large $n$,
$\MS(n,r)=n/r$ whenever $(3+\varepsilon)n/\log n\le r\le n$.

Both bounds for $3\le r\le n$ also hold when the maximum is restricted to
strings ending in a unique smallest character.
\end{theorem}
Thus a logarithmic ratio is attainable for $3\le r\le n/\log n$.
For $r\ge(3+\varepsilon)n/\log n$, every run after reversal can have length one.

\paragraph{Additive sensitivity.}
We next consider the increase in the number of BWT runs under reversal.
Bannai et~al.~\cite[Proposition~10]{ban} gave an infinite family of strings
with $r(T\R)-r(T)=n/5$. How close can this increase be to $n$?
For each feasible pair $(n,r)$, we define the \term{additive sensitivity}
of $r$ under reversal by
\[
  \AS(n,r)=\max_{|T|=n,\ r(T)=r}\{r(T\R)-r(T)\}
           =r\bigl(\MS(n,r)-1\bigr).
\]
For fixed $n$ and $r$, the same strings maximize the ratio and the difference.
In particular, any string attaining the maximum possible ratio $n/r$
also attains the maximum possible increase $n-r$.
Theorem~\ref{th:rev} yields the following tight bounds.
\begin{corollary}[Additive sensitivity]\label{cor:add}
Over unrestricted alphabets, for every sufficiently large $n$,
\[
  \AS(n,r)=\Theta\!\left(\min\{r\log n,n-r\}\right)
  \qquad (3\le r<n).
\]
For $r<3$ or $r=n$, the additive sensitivity is zero.
For any fixed $\varepsilon>0$ and sufficiently large $n$,
$\AS(n,r)=n-r$ whenever $(3+\varepsilon)n/\log n\le r\le n$.
Moreover,
\[
  \max_{|T|=n}\{r(T\R)-r(T)\}=n-\Theta(n/\log n).
\]
The same bounds hold for strings ending in a unique smallest character ($r\ge 2$).
\end{corollary}

\paragraph{Suffixient sets.}
For strings with an end-marker, the logarithmic upper bound in
Theorem~\ref{th:rev} follows from a stronger result on suffixient sets.
A set of positions in $U\$$ is \term{suffixient} if it contains an ending
position of every substring $Wc$ such that $c$ is a character and at least
two distinct characters follow $W$ in $U\$$.
Let $\chi(U\$)$ be the size of a smallest such set.
Fujimaru et~al.~\cite[Section~8]{fuj} asked whether $r(U\$)=O(\chi(U\$)\log n)$.

By Depuydt et~al.~\cite[Lemma~1]{dep}, $\chi(U\R\$)\le 2r(U\$)$.
Thus an affirmative answer implies $r(U\R\$)=O(r(U\$)\log n)$.
For the family of Bannai et~al.~\cite[Proposition~35 in the full version]{ban},
the same inequality gives $r(U\R\$)/\chi(U\R\$)=\Omega(\log n)$
for infinitely many lengths.

\begin{theorem}[Smallest suffixient sets]\label{th:chi}
For every nonempty string $U$ with $n=|U\$|$,
$r(U\$)=O(\chi(U\$)\log n)$. This bound is tight even for binary strings $U$.
For every sufficiently large $n$, there exists a binary string $U$ of length $n-1$ with
\[
 \chi(U\$)=r(U\R\$)=3 \qquad\text{and}\qquad r(U\$)=\Theta(\log n).
\]
\end{theorem}
Taking $T=U\R\$$ gives the third row of Table~\ref{tab:ratio}.
For example, Figure~\ref{fig:rows} shows $r(T_0\$)=3$ and $r(T_0\R\$)=9$.
The ratio is $9/3=3$ and the increase is $9-3=6$.

\paragraph{Organization of the paper.}
Sections~\ref{sec:marks} and~\ref{sec:upper} give a common proof of the two upper bounds.
For a non-unary circular string, $b$ marks covering all right-extensions imply $O(b\log n)$ BWT runs.
We obtain the marks from the run boundaries before reversal for Theorem~\ref{th:rev}
and from a smallest suffixient set for Theorem~\ref{th:chi}.
Sections~\ref{sec:pal}--\ref{sec:bin} give the lower bounds.
We prove Corollary~\ref{cor:add} at the end of Section~\ref{sec:complete}.
Section~\ref{sec:conclusions} concludes the paper.
Appendix~\ref{app:direct} gives a direct proof of Lemma~\ref{lem:transfer}.

\section{Right-extensions and marked positions}\label{sec:marks}
For both upper bounds we consider a circular string $S$. For Theorem~\ref{th:rev},
$S$ is $T\R$ or any of its rotations. For Theorem~\ref{th:chi}, $S=U\$$.
Let $S$ be non-unary and of length $m$. A row starting at position $i$ reads $m$
characters cyclically from $i$. Its \term{label} is $S[i-1]$, where positions are taken
modulo $m$. The labels in lexicographic row order form $\BWT(S)$. Equal rows
have equal labels. String positions start at one, and row ranks start at zero.
Let $f(W)$ be the number of starting positions of $W$ in $S$, with $f(\epsilon)=m$.

\paragraph{The LF mapping.}
Let $F$ and $L$ denote the first and last columns of the sorted rows.
For each character $a$, $\lf$ maps its $k$th occurrence in $L$ to its $k$th
occurrence in $F$. Moving the last character of the row at rank $i$ to the
front yields the row at rank $\lf(i)$, since this operation preserves the order
of distinct rows with the same label. Ties do not affect the resulting rotation.

A substring $W$ of the circular string $S$ is said to be \term{left-maximal}
(resp., \term{right-maximal}) if at least two distinct characters precede
(resp., follow) occurrences of $W$ in $S$. The empty string $\epsilon$ is both.
No substring of length $m$ has either property. For any right-maximal substring
$W$ and any character $c$ such that $Wc$ occurs in $S$, we call $Wc$ a
\term{right-extension} of $W$. A mark at position $j$ \term{covers} $Wc$
if an occurrence of $Wc$ ends at $j$.
\par
For $S=U\R\$$, we will use the BWT of $U\$$ to find marks in $S$.
The key observation is that for any right-maximal $W$, we can read its following characters in $S$
from the BWT entries of the rows beginning with $W\R$ in $U\$$.
We first illustrate this correspondence in Figure~\ref{fig:rows}.

\clearpage

\paragraph{A running example.}
Let $T_0=\bb{101101011011010110101101101011011}$ be a binary string of length 33.
Consider $X=T_0\$$ and $S=T_0\R\$$.
Since $\$$ is unique, the suffixes in each half of
Figure~\ref{fig:rows} occur in the same order as the rotations. We have
\[
 \BWT(X)=\bb1^{21}\$\bb0^{12},\qquad
 \BWT(S)=\bb1^{13}\,\bb0\,\bb1^5\,\bb0\,\bb1^2\,\bb0\,\bb1\,\bb0^9\,\$.
\]
Thus $r(T_0\$)=3$ and $r(T_0\R\$)=9$. We use $T_0$ to illustrate both
the upper bound in Section~\ref{sec:upper} and the lower bound in Section~\ref{sec:pal}.

\begin{center}
\begin{minipage}{\linewidth}
\captionsetup{type=figure}
\centering
\begin{tikzpicture}[x=1mm,y=-4.58mm]
\newcommand{\suffixrow}[4]{%
  \node[anchor=east,inner sep=0pt,text=ink!78,font=\footnotesize] at (6,#1) {#1};
  \node[anchor=east,inner sep=0pt,text=ink!78,font=\footnotesize] at (13.3,#1) {#2};
  \node[inner sep=0pt,font=\ttfamily\bfseries\small] at (20.1,#1) {\strut #3};
  \node[anchor=west,inner sep=0pt,font=\ttfamily\fontsize{8.5}{9}\selectfont] at (25.3,#1) {\strut #4};}
\newcommand{\suffixhead}[3]{%
  \node[font=\bfseries] at (39,-3.05) {#1\quad #2\quad #3};
  \draw[ink,line width=.65pt] (0,-2.29)--(78.6,-2.29);
  \node[font=\footnotesize,inner sep=0pt] at (3.8,-1.42) {Rank};
  \node at (11.4,-1.42) {$i$};
  \node[font=\scriptsize\bfseries] at (20.1,-1.42) {BWT};
  \node[anchor=west,inner sep=0pt,font=\footnotesize] at (25.8,-1.42) {Suffix starting at $i$};
  \draw[rulegray,thin] (0,-.59)--(78.6,-.59);
  \draw[ink,line width=.65pt] (0,33.59)--(78.6,33.59);}
\newcommand{\runband}[3]{\fill[#3] (16.7,#1-.5) rectangle (23.5,#2+.5);}
\newcommand{\runbreak}[1]{\draw[ink!80,line width=.5pt] (16.7,#1-.5)--(23.5,#1-.5);}
\begin{scope}
\suffixhead{(a) Before reversal}{$X=T_0\$$}{3 runs}
\runband{0}{20}{teal!14}
\runband{21}{21}{ink!12}
\runband{22}{33}{rust!14}
\foreach \k in {21,22} \runbreak{\k}
\fill[teal!14] (25.1,17.5) rectangle (31.75,25.5);
\draw[ink,line width=.85pt] (16.45,19.5) rectangle (23.75,22.5);
\suffixrow{0}{34}{1}{\$}
\suffixrow{1}{13}{1}{010110101101101011011\$}
\suffixrow{2}{26}{1}{01011011\$}
\suffixrow{3}{5}{1}{01011011010110101101101011011\$}
\suffixrow{4}{18}{1}{0101101101011011\$}
\suffixrow{5}{31}{1}{011\$}
\suffixrow{6}{10}{1}{011010110101101101011011\$}
\suffixrow{7}{23}{1}{01101011011\$}
\suffixrow{8}{2}{1}{01101011011010110101101101011011\$}
\suffixrow{9}{15}{1}{0110101101101011011\$}
\suffixrow{10}{28}{1}{011011\$}
\suffixrow{11}{7}{1}{011011010110101101101011011\$}
\suffixrow{12}{20}{1}{01101101011011\$}
\suffixrow{13}{33}{1}{1\$}
\suffixrow{14}{12}{1}{1010110101101101011011\$}
\suffixrow{15}{25}{1}{101011011\$}
\suffixrow{16}{4}{1}{101011011010110101101101011011\$}
\suffixrow{17}{17}{1}{10101101101011011\$}
\suffixrow{18}{30}{1}{1011\$}
\suffixrow{19}{9}{1}{1011010110101101101011011\$}
\suffixrow{20}{22}{1}{101101011011\$}
\suffixrow{21}{1}{\$}{101101011011010110101101101011011\$}
\suffixrow{22}{14}{0}{10110101101101011011\$}
\suffixrow{23}{27}{0}{1011011\$}
\suffixrow{24}{6}{0}{1011011010110101101101011011\$}
\suffixrow{25}{19}{0}{101101101011011\$}
\suffixrow{26}{32}{0}{11\$}
\suffixrow{27}{11}{0}{11010110101101101011011\$}
\suffixrow{28}{24}{0}{1101011011\$}
\suffixrow{29}{3}{0}{1101011011010110101101101011011\$}
\suffixrow{30}{16}{0}{110101101101011011\$}
\suffixrow{31}{29}{0}{11011\$}
\suffixrow{32}{8}{0}{11011010110101101101011011\$}
\suffixrow{33}{21}{0}{1101101011011\$}
\end{scope}
\begin{scope}[xshift=80.6mm]
\suffixhead{(b) After reversal}{$S=T_0\R\$$}{9 runs}
\foreach \a/\b in {0/12,14/18,20/21,23/23} \runband{\a}{\b}{teal!14}
\foreach \a/\b in {13/13,19/19,22/22,24/32} \runband{\a}{\b}{rust!14}
\runband{33}{33}{ink!12}
\foreach \k in {13,14,19,20,22,23,24,33} \runbreak{\k}
\fill[teal!14] (25.1,25.5) rectangle (31.75,33.5);
\suffixrow{0}{34}{1}{\$}
\suffixrow{1}{32}{1}{01\$}
\suffixrow{2}{27}{1}{0101101\$}
\suffixrow{3}{14}{1}{01011010110110101101\$}
\suffixrow{4}{19}{1}{010110110101101\$}
\suffixrow{5}{6}{1}{0101101101011010110110101101\$}
\suffixrow{6}{29}{1}{01101\$}
\suffixrow{7}{24}{1}{0110101101\$}
\suffixrow{8}{11}{1}{01101011010110110101101\$}
\suffixrow{9}{16}{1}{011010110110101101\$}
\suffixrow{10}{3}{1}{0110101101101011010110110101101\$}
\suffixrow{11}{21}{1}{0110110101101\$}
\suffixrow{12}{8}{1}{01101101011010110110101101\$}
\suffixrow{13}{33}{0}{1\$}
\suffixrow{14}{31}{1}{101\$}
\suffixrow{15}{26}{1}{10101101\$}
\suffixrow{16}{13}{1}{101011010110110101101\$}
\suffixrow{17}{18}{1}{1010110110101101\$}
\suffixrow{18}{5}{1}{10101101101011010110110101101\$}
\suffixrow{19}{28}{0}{101101\$}
\suffixrow{20}{23}{1}{10110101101\$}
\suffixrow{21}{10}{1}{101101011010110110101101\$}
\suffixrow{22}{15}{0}{1011010110110101101\$}
\suffixrow{23}{2}{1}{10110101101101011010110110101101\$}
\suffixrow{24}{20}{0}{10110110101101\$}
\suffixrow{25}{7}{0}{101101101011010110110101101\$}
\suffixrow{26}{30}{0}{1101\$}
\suffixrow{27}{25}{0}{110101101\$}
\suffixrow{28}{12}{0}{1101011010110110101101\$}
\suffixrow{29}{17}{0}{11010110110101101\$}
\suffixrow{30}{4}{0}{110101101101011010110110101101\$}
\suffixrow{31}{22}{0}{110110101101\$}
\suffixrow{32}{9}{0}{1101101011010110110101101\$}
\suffixrow{33}{1}{\$}{110110101101101011010110110101101\$}
\end{scope}
\end{tikzpicture}
\caption{The BWTs of $X$ and $S$. Read each suffix from left to right
and each BWT from top to bottom. The entry next to a suffix is its preceding
character, which is $\$$ for $i=1$. Horizontal lines in the BWT columns
separate runs. The box in (a) encloses the three entries at the two run
boundaries. The shaded prefixes $\bb{1011}$ in (a) and $\bb{1101}$ in (b)
are reversals of each other.}\label{fig:rows}
\end{minipage}
\end{center}

For example, the suffix of $S$ of rank 26 starts at position 30 and is
$\bb{1101}\$$. Its BWT entry is $S[29]=\bb0$. In fact, all eight rows of
ranks 26 to 33 start with $\bb{1101}$. To find the characters following
$\bb{1101}$, we will use the three boxed entries in Figure~\ref{fig:rows}(a).
\clearpage

\paragraph{Marks obtained by reversal.}
A character following $W$ in $S$ precedes $W\R$ in $S\R$. We thus obtain
the following circular version of the observation of
Depuydt et~al.~\cite[Lemma~1]{dep}.

\begin{lemma}\label{lem:marks}
All right-extensions in $S$ can be covered by at most $2(r(S\R)-1)$ marks.
\end{lemma}
\begin{proof}
Each row of $S\R$ reads backward in $S$ from some position $j-1$ and has label
$S[j]$. For each pair of adjacent rows with distinct labels, mark both corresponding
positions in $S$. There are $r(S\R)-1$ such pairs, so we mark at most $2(r(S\R)-1)$ positions.

For a right-maximal $W$, the labels of the rows beginning with $W\R$ are precisely
the characters following $W$. These rows form an interval with at least two distinct
labels. For each such label $c$, some row with label $c$ is adjacent to a row with a
different label within this interval. The position marked for the former row covers $Wc$.
\end{proof}

In Figure~\ref{fig:rows}, $S\R=\$T_0$ is a rotation of $X$. Hence the rows of
$S\R$ are precisely those in (a). The row starting at $i$ in $X$ reads
backward in $S$ from $j-1$, where $j=35-i$. Its label is $X[i-1]=S[j]$,
with indices taken modulo 34.
The two run boundaries share the row of rank 21, so only three marks are needed.

\begin{table}[!htbp]
\centering
\caption{The three boxed entries in Figure~\ref{fig:rows}(a). Each row starts
with $\bb{1011}$. Reading these four bits backward and appending the BWT
entry yields a right-extension of $\bb{1101}$ in $S$.}\label{tab:marks}
\renewcommand{\arraystretch}{1.13}
\begin{tabular*}{.97\linewidth}{@{\extracolsep{\fill}}cccccc@{}}
\toprule
Rank in $X$ & Start $i$ & BWT entry & Mark $j$ in $S$ & $S[j-4..j]$ & Ranks in $S$\\
\midrule
20 & 22 & $\bb1$ & 13 & $\bb{1101}\mathbf{1}$ & 31--33\\
21 &  1 & $\$$   & 34 & $\bb{1101}\mathbf{\$}$ & 26\\
22 & 14 & $\bb0$ & 21 & $\bb{1101}\mathbf{0}$ & 27--30\\
\bottomrule
\end{tabular*}
\end{table}

For example, the row of rank 22 starts at $i=14$ and has label $\bb0$.
Since $S[17..21]=\bb{11010}$, the mark at 21 covers $\bb{11010}$.
The last column of Table~\ref{tab:marks} lists all rows in Figure~\ref{fig:rows}(b)
beginning with each of the three right-extensions.

\paragraph{Marks obtained from a suffixient set.}
For $S=U\$$, a suffixient set consists of positions covering all right-extensions
in the linear string $S$~\cite{fuj}. Its minimum size is $\chi(U\$)$.
Since $\$$ occurs only once, no right-maximal substring $W$ of the circular
string can contain $\$$. Thus $Wc$ cannot cross the end of $S$, even if $c=\$$.
Conversely, two distinct characters following $W$ in the linear string also
follow $W$ on the circle. Hence the same positions suffice in both cases.

\section{Bounding the number of BWT runs}\label{sec:upper}
Suppose that $b$ marked positions cover all right-extensions in $S$.
In this section, we show that $r(S)=O(b\log m)$. We partition the BWT
into blocks of identical characters. Several consecutive blocks may form a
single run. We use the marked positions to bound the number of infrequent
blocks and a trie to bound the number of runs formed by the frequent blocks.

\subsection{A trie of left-maximal substrings}
Let $\mathcal T$ be the trie whose nodes are the left-maximal substrings $W$ of $S$.
The parent of a nonempty $W$ is obtained by deleting its last character,
since every prefix of $W$ is also left-maximal.

At node $W$, group the rows beginning with $W$ by their next character $c$.
Process the groups in lexicographic order. If $Wc$ is left-maximal, visit the child
$Wc$ recursively. Otherwise the rows in the group have the same label $a$.
Output this interval as a \term{block} of $a$'s. Starting at $\epsilon$, we obtain
the whole BWT. Each block corresponds to a right-extension $Wc$. Indeed, if
$c$ were the only character following $W$, then $W$ and $Wc$ would have the
same preceding characters and $Wc$ would be left-maximal.

Consider the eight rows starting with $\bb{1101}$ in Figure~\ref{fig:rows}(b).
By Table~\ref{tab:marks}, the groups for $\bb{1101}\$$ and $\bb{11010}$ yield
the blocks $\bb0$ and $\bb0^4$. The group for $\bb{11011}$ has labels $\bb{00}\$$,
so we visit this child. Its three rows agree up to $\bb{110110101101}$, where
the next characters are $\$$, $\bb0$, and $\bb1$. We obtain three more blocks.
Within this interval the five blocks form just two runs, $\bb0^7$ and $\$$.

In Section~\ref{sec:freq} we label the nodes of $\mathcal T$ and bound the number of
label changes along each root-to-leaf path. We first bound the number of such paths.
For each mark $j$, let $B_j$ consist of the $m$ characters read backward from $j-1$
in $S$. Let $\mathcal B$ be the trie of these $b$ strings (Figure~\ref{fig:tries}).

\begin{lemma}\label{lem:leaves}
For each leaf $W$ of $\mathcal T$, $W\R$ is a branching node of $\mathcal B$.
Consequently, $\mathcal T$ has at most $b-1$ leaves.
\end{lemma}
\begin{proof}
At a leaf $W$, every group for $Wc$ is a block. At least two of the blocks
have different labels since $W$ is left-maximal. If a mark at $j$ covers $Wc$
and the corresponding block has label $a$, then $B_j$ begins with $W\R a$.
Thus two different characters follow $W\R$ in $\mathcal B$. Distinct leaves give
distinct branching nodes, of which there are at most $b-1$.
\end{proof}

In Figure~\ref{fig:tries}(a), $U=S[22..33]$ and $Z=S[15..33]$ are the two leaves.
The rows of ranks 31 to 33 in Figure~\ref{fig:rows}(b) start with $U\$$, $U\bb0$,
and $U\bb1$, ending at 34, 21, and 13, respectively. Hence $B_{34}$ and $B_{21}$
start with $U\R\bb0$, whereas $B_{13}$ starts with $U\R\$$.
Similarly, the rows of ranks 22 and 23 yield the branching at $Z\R$.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}
\node at (3,0) {\dg{(a) Left-maximal substrings $\mathcal T$}};
\node at (11,0) {\dg{(b) Backward strings $\mathcal B$}};
\draw[rulegray!45] (7,.2)--(7,-3.8);
\node[pt] (e) at (3,-.60) {$\epsilon$};
\node[pt] (o) at (3,-1.54) {$\bb1$};
\node[draw=ink,rounded corners=3pt,inner sep=3pt] (a) at (1.25,-2.48) {$\bb{1011010}$};
\node[pt] (b) at (4.75,-2.48) {$\bb{11}$};
\node[pt,alt] (z) at (1.25,-3.53) {$Z$};
\node[pt,key] (u) at (4.75,-3.53) {$U$};
\draw[edge] (e)--(o)--(b);
\draw[edge,dashed] (o)--(a) (a)--(z) (b)--(u);
\node[anchor=east,font=\footnotesize] at (.77,-3.53) {$|Z|=19$};
\node[anchor=west,font=\footnotesize] at (5.23,-3.53) {$|U|=12$};
\node[pt] (r) at (11,-.6) {$\epsilon$};
\node[pt,key] (ur) at (11,-1.54) {$U\R$};
\node[pt,alt] (zr) at (12.32,-2.57) {$Z\R$};
\foreach \i/\x in {13/8.78,34/11.08,21/13.56}
 \node[draw=ink!60,fill=ink!3,rounded corners=1.5pt,inner sep=3pt] (p\i) at (\x,-3.53) {$B_{\i}$};
\draw[edge,dashed] (r)--(ur);
\draw[edge] (ur)--node[el]{$\$$}(p13);
\draw[edge] (ur)--node[el]{$\bb0$}(zr);
\draw[edge] (zr)--node[el]{$\bb1$}(p21);
\draw[edge] (zr)--node[el]{$\bb0$}(p34);
\end{tikzpicture}
\caption{The tries for Figure~\ref{fig:rows}. We omit intermediate nodes with one child.
In (b), edge labels indicate the first character after a branch. The leaves
from left to right correspond to ranks 20, 21, and 22 of $X$.}\label{fig:tries}
\end{figure}

\subsection{The number of infrequent blocks}\label{sec:infreq}
If the block for $Wc$ has label $a$, then $a$ precedes every occurrence of $Wc$
but may precede only a few occurrences of $W$. We call this block
\term{infrequent} if $f(aW)\le 2f(W)/3$, and \term{frequent} otherwise.
This condition depends on all occurrences of $W$, irrespective of the block length.

For instance, seven of the eight occurrences of $\bb{1101}$ in
Figure~\ref{fig:rows}(b) are preceded by $\bb0$. Thus the blocks for
$\bb{1101}\$$ and $\bb{11010}$ are both frequent, although their lengths
are one and four, respectively. Table~\ref{tab:infreq} lists all the blocks.

We assign each infrequent block to a mark covering $Wc$.

\begin{lemma}\label{lem:infrequent}
At most $\log_{3/2}m$ infrequent blocks are assigned to each mark.
\end{lemma}
\begin{proof}
Fix a mark. The last character $c$ is fixed and there is at most one $W$ of
each length for which $Wc$ ends at the mark. Consider two successive blocks
for $Wc$ and $Uc$ in increasing order of $|W|$. Let $a$ be the label of the
former. Since $Wc$ is a proper suffix of $Uc$ and every occurrence of $Wc$
is preceded by $a$, $aW$ is a suffix of $U$. It follows that
\[
                f(U)\le f(aW)\le \tfrac23 f(W).
\]
For the first block $f(W)\le m$, and for the last block $f(aW)\ge1$.
Thus $1\le m(2/3)^k$ for $k$ blocks, which proves the claim.
\end{proof}

\begin{table}[!htbp]
\centering
\caption{The 16 blocks of $\BWT(S)$ in Figure~\ref{fig:rows}(b), in order.
For each $Wc$, the block consists of the labels $a$ of the rows beginning
with $Wc$, and $j$ is a mark covering $Wc$. We use $U$ and $Z$ from
Figure~\ref{fig:tries}.}\label{tab:infreq}
\small
\renewcommand{\arraystretch}{1.1}
\begin{tabular*}{.96\linewidth}{@{\extracolsep{\fill}}clccccc@{}}
\toprule
Ranks & $Wc$ & Block & $j$ & $f(W)$ & $f(aW)$ & Frequent\\
\midrule
  0 & $\bb{\$}$ & $\bb{1}$ & 34 & 34 & 21 & No\\
  1--12 & $\bb{0}$ & $\bb{1}^{12}$ & 21 & 34 & 21 & No\\
  13 & $\bb{1\$}$ & $\bb{0}$ & 34 & 21 & 12 & No\\
  14 & $\bb{101\$}$ & $\bb{1}$ & 34 & 12 & 8 & No\\
  15--18 & $\bb{1010}$ & $\bb{1}^{4}$ & 21 & 12 & 8 & No\\
  19 & $\bb{101101\$}$ & $\bb{0}$ & 34 & 7 & 4 & No\\
  20 & $\bb{10110101101\$}$ & $\bb{1}$ & 34 & 4 & 3 & \textbf{Yes}\\
  21 & $\bb{101101011010}$ & $\bb{1}$ & 21 & 4 & 3 & \textbf{Yes}\\
  22 & $Z\bb{\$}$ & $\bb{0}$ & 34 & 2 & 1 & No\\
  23 & $Z\bb{0}$ & $\bb{1}$ & 21 & 2 & 1 & No\\
  24--25 & $\bb{1011011}$ & $\bb{0}^{2}$ & 13 & 7 & 4 & No\\
  26 & $\bb{1101\$}$ & $\bb{0}$ & 34 & 8 & 7 & \textbf{Yes}\\
  27--30 & $\bb{11010}$ & $\bb{0}^{4}$ & 21 & 8 & 7 & \textbf{Yes}\\
  31 & $U\bb{\$}$ & $\bb{0}$ & 34 & 3 & 2 & No\\
  32 & $U\bb{0}$ & $\bb{0}$ & 21 & 3 & 2 & No\\
  33 & $U\bb{1}$ & $\bb{\$}$ & 13 & 3 & 1 & No\\
\bottomrule
\end{tabular*}
\end{table}

For example, the infrequent blocks assigned to position 34 in order of
increasing $|W|$ start at ranks $0,13,14,19,31,22$. The corresponding
values of $f(W)$ are $34,21,12,7,3,2$. From rank 14 to rank 19, the
inequalities in Lemma~\ref{lem:infrequent} read
$f(\bb{101101})=7\le f(\bb{1101})=8=\tfrac23 f(\bb{101})$.

\subsection{The number of runs formed by frequent blocks}\label{sec:freq}
By Lemma~\ref{lem:infrequent}, we can remove all infrequent blocks and reinsert
them later with an increase of at most $2b\log_{3/2}m$ runs, since inserting
each block increases the number of runs by at most two.
In Table~\ref{tab:infreq}, removing the twelve infrequent blocks leaves the four
frequent blocks at ranks 20--21 and 26--30. They form two runs, $\bb1^2\bb0^5$.
Reinserting the twelve blocks increases the number of runs from two to nine.\par
For frequent blocks, the decrease in frequency in the proof of
Lemma~\ref{lem:infrequent} may be arbitrarily small. We use the fact that
for each $W$ there is at most one character $a$ such that $f(aW)>2f(W)/3$.
Thus all frequent blocks output at $W$ have the same label.

If such a character $a$ exists, we assign label $a$ to $W$. Otherwise $W$
inherits its parent's label. We add a dummy parent of the root with a label
outside the alphabet. A node \term{changes the label} if its label differs from
its parent's label. The following lemma shows that the frequency decreases
by more than a factor of two between successive label changes.

\begin{lemma}\label{lem:half}
Let $W$ and $U$ be successive nodes that change the label on a downward path
of $\mathcal T$, with $W$ above $U$. Then $f(U)<f(W)/2$.
\end{lemma}
\begin{proof}
Let $a$ and $a'$ be their respective labels. Since $a\ne a'$ and $W$ is a
prefix of $U$, every occurrence of $a'U$ starts with $a'W$. Hence
\[
 \tfrac23 f(U)< f(a'U)\le f(a'W)\le f(W)-f(aW)<\tfrac13 f(W). \qedhere
\]
\end{proof}

Lemma~\ref{lem:half} explains the choice of $2/3$. The new label accounts for
more than two thirds of the occurrences at $U$ and less than one third at $W$.
Each root-to-leaf path therefore has at most $1+\log m$ changes, including a
possible change at the root. By Lemma~\ref{lem:leaves}, at most
$(b-1)(1+\log m)$ edges change the label. It remains to relate the order in
which we cross these edges to the order of the blocks in the BWT.
\par
In Figure~\ref{fig:tries}(a), $\bb1$ precedes three of the four occurrences of
$\bb{1011010}$, and $\bb0$ precedes seven of the eight occurrences of $\bb{11}$.
Only these two nodes change the label, one on each path.
The frequent blocks in their subtrees yield $\bb1^2$ and $\bb0^5$, respectively.

In Figure~\ref{fig:dfs} we use a different string to illustrate two
label changes on one path. On another path, nine frequent blocks form a single run.
\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\node at (2.65,.12) {\dg{(a) Node labels}};
\node at (10.2,.12) {\dg{(b) Depth-first traversal}};
\draw[rulegray!55] (5.88,.3)--(5.88,-3.31);
\node (r) at (2.65,-.51) {$\epsilon:\bb a$};
\node[key,rounded corners=2pt,inner sep=3pt] (a) at (1.14,-1.59) {$\bb a,\ldots,\bb a^{9}:\bb a$};
\node[alt,rounded corners=2pt,inner sep=3pt] (b) at (4.19,-1.59) {$\bb b:\bb b$};
\node (aa) at (1.14,-2.86) {$\bb a^{10},\bb a^{11}:\bb a$};
\node (bb) at (4.19,-2.86) {$\bb b^2,\bb b^3:\bb b$};
\draw[edge] (r)--(a);
\draw[rust,line width=1.25pt] (r)--node[el,above right=-.5mm,text=rust,font=\footnotesize]{change}(b);
\draw[edge,dashed] (a)--(aa) (b)--(bb);
\foreach \x/\w/\l/\em in {6.95/\epsilon/a/{},8.55/\bb a/a/{\bb a^9},10.15/\epsilon/a/{},11.75/\bb b/b/{\bb b},13.35/\epsilon/a/{\bb a}}{
 \node at (\x,-.58) {$\w$};
 \node[pt,fill=ink!3] at (\x,-1.59) {$\bb{\l}$};
 \node at (\x,-2.79) {$\em$};}
\foreach \x/\cl in {6.95/ink,8.55/ink,10.15/rust,11.75/rust}
  \draw[-Latex,\cl,thick] (\x+.41,-1.59)--(\x+1.19,-1.59);
\foreach \x in {8.55,11.75,13.35}
  \draw[axis] (\x,-2.04)--(\x,-2.46);
\end{tikzpicture}
\caption{For $S=\bb a^{12}\bb b^4\bb{ac}\$$, (a) shows each node with its label.
Dashed edges indicate inheritance. In (b) we contract each subtree to one visit.
The first nine frequent blocks form a single run of $\bb a$'s.}\label{fig:dfs}
\end{figure}
\Needspace{9\baselineskip}
\begin{lemma}\label{lem:frequent}
The BWT with the infrequent blocks removed has at most
$1+2(b-1)(1+\log m)$ runs.
\end{lemma}
\begin{proof}
Traverse $\mathcal T$ in depth-first order, visiting children in lexicographic
order. Record the label on entry to a node and after returning from each child.
Each edge is traversed at most twice. Thus the recorded sequence has at most
$2(b-1)(1+\log m)$ label changes.

During each visit, all frequent blocks output before the next traversal of
an edge have the recorded label. Thus we obtain the BWT without the infrequent
blocks by repeating each recorded label zero or more times. This operation
cannot increase the number of runs.
\end{proof}

In Figure~\ref{fig:dfs}, the label changes at the root and at $\bb b$.
Indeed, $\bb a$ occurs 13 times in $S$, and $\bb b$ precedes three
of the four occurrences of $\bb b$. As in Lemma~\ref{lem:half},
$f(\bb b)=4<19/2=f(\epsilon)/2$. At $\bb{bb}$ the proportion drops to $2/3$,
so the node inherits $\bb b$ but the block for $\bb{bba}$ is removed.
Returning to the root restores $\bb a$, the label of the block for $\bb c$.
The remaining sequence is $\bb a^9\bb{ba}$.

\subsection{The two upper bounds}\label{sec:apply}
Combining Lemmas~\ref{lem:infrequent} and~\ref{lem:frequent}, we obtain the
bound needed for both theorems.
\begin{proposition}\label{prop:upper}
If $b$ marks cover all right-extensions of a non-unary circular string $S$
of length $m$, then
\begin{equation}\label{eq:upper}
 r(S)\le 1+2(b-1)(1+\log m)+2b\log_{3/2}m.
\end{equation}
\end{proposition}
We first prove the upper bound in Theorem~\ref{th:rev}. If $T$ is unary, then
$T\R=T$. Otherwise, Lemma~\ref{lem:marks} with $S=T\R$ gives
$b\le 2(r(T)-1)$. Since $r(T\R)\le n$, it follows from~\eqref{eq:upper} that
$r(T\R)/r(T)=O(\min\{\log n,n/r(T)\})$.

For Theorem~\ref{th:chi}, take $S=U\$$ and $b=\chi(U\$)$ as in Section~\ref{sec:marks}.
It follows from~\eqref{eq:upper} that $r(U\$)=O(\chi(U\$)\log n)$.

\paragraph{Fewer than three runs.}
If $r(T)=1$, then $T$ is unary and $T\R=T$.
Suppose $r(T)=2$ with characters $a<b$. The smallest rotation begins with a
longest run of $a$'s and is preceded by $b$. Thus $F=a^p b^q$ and $L=b^q a^p$.
The reflection $\rho(i)=(p-1-i)\bmod n$ reverses the ranks within each run of $F$.
Hence $F$ has the same character at ranks $i$ and $\rho(i)$.
Since $\lf$ adds $p$ modulo $n$, we have $\rho(\lf(i))=\lf^{-1}(\rho(i))$.
Thus reading $n$ characters of $F$ along $\lf$ from $i$ gives the same string
as reading along $\lf^{-1}$ from $\rho(i)$. The former reads a rotation backward
and the latter reads one forward, even for equal rotations.
Hence $T\R$ is a rotation of $T$ and $\BWT(T\R)=\BWT(T)$.

\section{A logarithmic increase starting with three runs}\label{sec:pal}
Bannai et~al.~\cite{ban} attained a logarithmic ratio for infinitely many lengths.
We attain it for every sufficiently large length with just three initial runs,
the minimum allowing an increase. To obtain $\chi(U\$)=3$ as well, we make the two run
boundaries in $\BWT(U\R\$)$ share a row as in Figure~\ref{fig:rows}(a).
\subsection{Moving one bit across a palindrome}\label{sec:bit}
In Figure~\ref{fig:rows}, $T_0=V\bb1$ for a palindrome $V$ of length 32.
Since $(V\bb1)\R=\bb1V$, reversal moves the last bit to the front.
Thus $V$ is followed by $\bb1$ in $V\bb1\$$ and by $\$$ in $\bb1V\$$.

Let $N$ and $P$ be integers with $1<P<N/2$ and $\gcd(N,P)=1$, let $D=N-P$, and let $y_i=iP\bmod N$ in $\{0,\ldots,N-1\}$. Define $V$ of length $N-2$ by
\[
  V[N-i]=\begin{cases}\bb{0}&y_i<P,\\\bb{1}&y_i>P,\end{cases}
  \qquad 2\le i\le N-1.
\]
In this range $y_i\notin\{0,P\}$. Reflection pairs $i$ with $N+1-i$. Since $y_{N+1-i}=(P-y_i)\bmod N$ is on the same side of $P$ as $y_i$, we have $V=V\R$.

\Needspace{7\baselineskip}
Let $X=V\bb1\$$. For $N=34$ and $P=13$, we obtain $X=T_0\$$ in
Figure~\ref{fig:rows}(a). The following lemma explains the three runs and the three marks.
\begin{lemma}\label{lem:pal}
We have $\BWT(X)=\bb1^{D}\$\bb0^{P-1}$ and
$\chi(\bb1V\$)=r(V\bb1\$)=3$.
\end{lemma}
\begin{proof}
Consider the candidate columns $F=\$\bb0^{P-1}\bb1^D$ and
$L=\bb1^D\$\bb0^{P-1}$. Stable matching from $L$ to $F$ adds $P$ modulo $N$.
This is a single cycle since $\gcd(N,P)=1$. Starting at rank zero, after $i$
steps we read $F[1+y_i]=X[N-i]$ for $0\le i<N$, by the definition of $V$.

For completeness, the rows obtained by following the inverse matching are
in lexicographic order. Whenever two first characters agree, deleting them
preserves the order of their ranks by stability. The unique end-marker guarantees
an eventual mismatch, and $F$ is sorted. Hence $L$ is indeed $\BWT(X)$.

The reversal of $\bb1V\$$ is a rotation of $X$. In $L$, the two run
boundaries share the row labeled $\$$. Thus in the proof of Lemma~\ref{lem:marks}
we mark only three positions, corresponding to ranks $D-1,D,D+1$.
At least three are necessary since $\bb0,\bb1,\$$ are right-extensions of $\epsilon$.
\end{proof}

For example, each LF step in Figure~\ref{fig:rows}(a) adds 13 modulo 34.
Starting at rank 0, we visit ranks $0,13,26,5,18,31,\ldots$ and read
$\$\bb{11011}$ in $F$. These are the last six characters of $X$ in reverse
order. The three ranks $D-1,D,D+1$ are exactly those of Table~\ref{tab:marks}.

To obtain a lower bound on $r(\bb1V\$)$, we consider rows whose labels
alternate in lexicographic order. Any two successive rows in this subsequence
belong to distinct runs, even if the rows are not consecutive in the BWT.

Consider the suffixes of $V$ of lengths 6, 11, and 19 in Figure~\ref{fig:pal}.
The longer two begin with $\bb{1011010}$. Thus $\bb{101101}$ comes last
when followed by $\bb1$ and first when followed by $\$$.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\node at (3.08,.17) {\dg{(a) $X=V\bb1\$$}};
\node at (12.08,.17) {\dg{(b) $S=\bb1V\$$}};
\foreach \x in {0,9}{
 \begin{scope}[shift={(\x,0)}]
 \node[font=\footnotesize] at (.37,-.36) {Rank};
 \node[font=\footnotesize] at (1.42,-.36) {BWT};
 \node[font=\footnotesize,anchor=west] at (1.98,-.36) {Suffix};
 \draw[rulegray] (0,-.68)--(6.32,-.68);
 \draw[rulegray] (0,-2.59)--(6.32,-2.59);
 \end{scope}}
\foreach \y/\k/\a/\v in {1/20/1/10110101101,2/22/0/1011010110110101101,3/23/0/101101}{
 \node at (.37,{-.37-.63*\y}) {$\k$};
 \node[fill=ink!7,minimum width=6mm,minimum height=5.6mm,inner sep=0pt] at (1.42,{-.37-.63*\y}) {$\bb{\a}$};
 \node[anchor=west] at (1.98,{-.37-.63*\y}) {$\bb{\v}\textcolor{rust}{\underline{\bb1}}\$$};}
\foreach \y/\k/\a/\v in {1/19/0/101101,2/20/1/10110101101,3/22/0/1011010110110101101}{
 \node at (9.37,{-.37-.63*\y}) {$\k$};
 \node[fill=teal!12,minimum width=6mm,minimum height=5.6mm,inner sep=0pt] at (10.42,{-.37-.63*\y}) {$\bb{\a}$};
 \node[anchor=west] at (10.98,{-.37-.63*\y}) {$\bb{\v}\textcolor{teal}{\underline{\$}}$};}
\draw[axis] (6.46,-1)--(8.86,-1.63);
\draw[axis] (6.46,-1.63)--(8.86,-2.26);
\draw[-Latex,rust,very thick,preaction={draw=white,line width=3pt}] (6.46,-2.26)--(8.86,-1);
\end{tikzpicture}
\caption{Each arrow matches the same suffix of $V$ in Figure~\ref{fig:rows}(a) and (b).
The character following $V$ is underlined. The labels change order from
$\bb{100}$ to $\bb{010}$, forcing three distinct runs in (b).}\label{fig:pal}
\end{figure}

All three labels lie inside $V$. Their order in Figure~\ref{fig:pal}(b) is preserved
whenever the character following $V$ is smaller than $\bb0$.
\Needspace{10\baselineskip}

\subsection{Alternating labels after reversal}\label{sec:transfer}
In Figure~\ref{fig:pal}(b), three rows have alternating labels $\bb{010}$.
We now show how to obtain $\Omega(\log N)$ such rows for every sufficiently
large $N$. We use the palindrome from the single-edit construction
in~\cite[Appendix~A.4]{ine} with $N/3<P<N/2$. Appendix~\ref{app:direct} gives
a direct proof with $P<N/4$. Either choice suffices for both theorems.

\begin{lemma}\label{lem:transfer}
For every sufficiently large $N$, there exists an integer $1<P<N/2$ coprime to $N$
such that every circular string containing the corresponding palindrome $V$
followed by a character smaller than $\bb0$ has at least $2t-1$ BWT runs,
where $t=\lfloor(\log N)/32\rfloor$.
\end{lemma}
\begin{proof}
We first use~\cite[Lemma~27]{ine} to find $2t-1$ proper suffixes of $V$
such that their preceding bits alternate when the suffixes are sorted
lexicographically. We then show that the corresponding rows retain this
order whenever the character following $V$ is smaller than $\bb0$.

Choose coprime integers $P,s$ with $N=2P+s$ and $0<s<P$ as in~\cite[Lemma~27]{ine}.
Then $N/3<P<N/2$ and $\gcd(N,P)=1$. Consider the string $A\bb2$
of~\cite[Lemma~9 and Appendix~A.4]{ine}, where $\bb0<\bb1<\bb2$.
Its first column is $\bb0^P\bb1^{D-1}\bb2$, where $D=N-P$.
For $1\le i<N$, the row starting at $N-i$ has \emph{one-based} rank
$y_i=iP\bmod N$ in~\cite{ine}. Since $y_1=P$, we have $A[N-1]=\bb0$.
For $2\le i<N$, we have $y_i\notin\{0,P\}$, so the row starts with $\bb0$ if
$y_i<P$ and $\bb1$ if $y_i>P$. By the definition of $V$ in Section~\ref{sec:bit},
$A[N-i]=V[N-i]$. Thus $A\bb2=V\bb{02}$ differs from
$X=V\bb1\$$ in Lemma~\ref{lem:pal} only in the last two characters.

As in~\cite[Section~3.3]{ine}, replace the last two characters of $A\bb2$ by
an infinite string $Q$ whose first character is smaller than $\bb0$ ($h=1$
in~\cite{ine}). The number $p_1$ of rows of $A\bb2$ smaller than $Q$ is therefore zero. By~\cite[Lemma~27]{ine}, when we sort the strings
\[
              A[N-i..N-2]Q=V[N-i..N-2]Q,\qquad 3\le i\le N-2,
\]
in lexicographic order, their preceding characters $A[N-i-1]=V[N-i-1]$
contain $\bb0(\bb{10})^{t-1}$ as a subsequence.

Now consider an occurrence of $V$ as in the statement. Two of its suffixes
either differ at a bit or agree up to the end of the shorter one. In the latter
case the character following $V$ is smaller than the next bit of the longer
suffix. Thus the corresponding rows retain the above order. Their labels
also remain unchanged since they lie inside $V$. Hence the BWT has at least $2t-1$ runs.
\end{proof}

\subsection{Consequences for the two theorems}
In Figure~\ref{fig:rows}, $U=T_0\R$ illustrates Theorem~\ref{th:chi},
and $T=T_0\$$ illustrates the three-run case of Theorem~\ref{th:rev}.
\begin{proof}[Proof of Theorem~\ref{th:chi}]
Let $N=n$ and choose $P$ as in Lemma~\ref{lem:transfer}.
Let $U=\bb1V$. By Lemmas~\ref{lem:pal} and~\ref{lem:transfer}, we have
$\chi(U\$)=r(U\R\$)=3$ and $r(U\$)\ge2t-1=\Omega(\log n)$, respectively.
Since $\chi(U\$)=3$, Proposition~\ref{prop:upper} gives $r(U\$)=O(\log n)$.
\end{proof}

\paragraph{Theorem~\ref{th:rev} for $3\le r<10$.}
We add $s=r-3$ runs by replacing the end-marker in $X$ with $s+1$ characters.
Let $N=n-s$ and choose $P$ and $t$ as in Lemma~\ref{lem:transfer}.
Let $T=V\bb{1}c_0\cdots c_s$, where $\$=c_s<\cdots<c_0<\bb{0}$.
The rows starting at $c_s,\ldots,c_0$ come first, with labels
$c_{s-1},\ldots,c_0,\bb1$. Among the remaining rows, $c_0$ ends comparisons
as $\$$ did, and the row starting at position one has label $c_s$. Thus the BWT is
\[
                    c_{s-1}\cdots c_0\bb{1}^D c_s\bb{0}^{P-1},
\]
where $c_{s-1}\cdots c_0$ is empty for $s=0$. Thus $|T|=n$ and $r(T)=r$.
After reversal, $c_s$ follows $V$ on the circle. By Lemma~\ref{lem:transfer},
we have $r(T\R)=\Omega(\log n)$.

\section{Strings of length \texorpdfstring{$n$}{n} with \texorpdfstring{$r$}{r} BWT runs}\label{sec:blocks}
For $10\le r\le n$, we concatenate blocks whose contributions to $r(T)$ and
$r(T\R)$ add up. In Section~\ref{sec:exact}, we combine copies of $X_q$ and $X_2$
defined below to attain $r(T\R)=n$ for $r\ge(3+\varepsilon)n/\log n$.
For $\sqrt n\le r<(3+\varepsilon)n/\log n$, we again use $X_q$,
choosing $q$ as in Section~\ref{sec:complete} to obtain $r(T\R)=\Omega(\min\{r\log n,n\})$.
For $r<\sqrt n$, we use $V\bb1$ from Section~\ref{sec:pal}. To obtain both
$|T|=n$ and $r(T)=r$, we control $r$ and $n-r$ separately.

\subsection{A block with runs of length one after reversal}
For $q\ge2$, let $m=2^q$ and let $w_i$ be the $q$-bit representation of $i$, most significant bit first. Use distinct characters $D_{m-1}<\cdots<D_0<\bb{0}<\bb{1}$. Let
\[
 X_q=D_0w_0\R D_1w_1\R\cdots D_{m-1}w_{m-1}\R,\qquad |X_q|=(q+1)m.
\]
For instance, $X_3$ is
\[
 D_0\bb{000}\ D_1\bb{100}\ D_2\bb{010}\ D_3\bb{110}\ D_4\bb{001}\ D_5\bb{101}\ D_6\bb{011}\ D_7\bb{111}.
\]
Let $\runs(Y)$ denote the number of runs in $Y$. For nonempty $X$, let $L(X)$
be $\BWT(X\$)$ without its first entry. The remaining rows start in $X$ and
are in suffix order. Let $c(X)=1+\runs(L(X))$, where the extra run is for
a separator in Lemma~\ref{lem:join}. We may have $c(X)\ne r(X\$)$. In
Figure~\ref{fig:rows}, deleting the first entry only shortens the first run
in each BWT, so $c(T_0)=4$ and $c(T_0\R)=10$.
\begin{lemma}\label{lem:bits}
For $X=X_q$ we have
\[
 c(X)=3m,\quad c(X\R)=(q+1)m+1,\qquad
 r(X\$)=3m-1,\quad r(X\R\$)=(q+1)m+1.
\]
\end{lemma}
\begin{proof}
The $D_i$ rows come first, in decreasing order of $i$. In $X$, their labels
are the first bits of $w_{i-1}$ for $i>0$ and $\$$ for $i=0$, giving
$\bb{1}^{m/2-1}\bb{0}^{m/2}\$$. In $X\R$, their labels are the last bits of
$w_i$, giving $(\bb{10})^{m/2}$.

Fix a bit string $u$ of length $1\le s<q$. Rows beginning with $u$ followed by a delimiter or $\$$ form one interval, since these characters precede both bits. In either direction the indices $i$ in this interval decrease. In $X$ the following character is $D_{i+1}$, or $\$$ for $i=m-1$. In $X\R$ it is $D_i$.

In $X$, the first $s$ bits of $w_i$ equal $u\R$, so the indices form a consecutive range. The label is the next bit of $w_i$ after this fixed prefix, which changes just once. In $X\R$, the last $s$ bits of $w_i$ equal $u$. The indices decrease by $2^s$, so the bit just before $u$ alternates
(see Table~\ref{tab:bits} for $s=1$).

\begin{table}[!htbp]
\centering
\caption{Here $u$ fixes the first bit of $w_i$ in $X$ and the last in $X\R$. The middle bit is the label.}\label{tab:bits}
\begin{tabular}{@{}lcllc@{}}
\toprule
$q=3$, $u=\bb0$ & Indices $i$ & Corresponding $w_i$ & Labels & Runs\\\midrule
In $X$ & $3,2,1,0$ & $\bb{011},\bb{010},\bb{001},\bb{000}$ & $\bb{1100}$ & 2\\
In $X\R$ & $6,4,2,0$ & $\bb{110},\bb{100},\bb{010},\bb{000}$ & $\bb{1010}$ & 4\\\bottomrule
\end{tabular}
\end{table}

For $q=3$, the first five intervals for rows starting with a bit correspond
to $\bb0,\bb{00},\bb{000},\bb{001},\bb{01}$, in this order. The $\bb0$ interval
ends with label $\bb0$ and the $\bb{00}$ interval starts with label $\bb1$.
The rows for $\bb{000}$ and $\bb{001}$ have labels $D_0,D_4$ in $X$ and $D_1,D_2$ in $X\R$.

Each short interval starts with $\bb1$ and ends with $\bb0$. The $m$ full
bit strings have distinct labels (delimiters or $\$$). Thus no runs merge
across intervals, even after the $D_i$ rows. Each of the $2^s$ choices of
$u$ gives two runs in $X$ and $2^{q-s}$ in $X\R$. Summing over $1\le s<q$ gives
\[
 \runs(L(X))=3+2(m-2)+m=3m-1,\qquad
 \runs(L(X\R))=m+(q-1)m+m.
\]
Restoring the first row prepends $\bb1$ to $L(X)$ and $D_0$ to $L(X\R)$.
Only $D_0$ adds a run.
\end{proof}

For $q=3$, the $D_i$ rows, the groups with $s=1,2$, and the full bit strings
contribute $3+4+8+8=23$ runs to $L(X)$ and $8+8+8+8=32$ to $L(X\R)$.
Thus $c(X)=24$ and $c(X\R)=33$, whereas $r(X\$)=23$.

\subsection{Combining blocks without merging runs}
To make each block $U$ contribute exactly $c(U)$ runs before reversal and
$c(U\R)$ runs after reversal, we must prevent runs from merging at the
boundaries of the corresponding BWT intervals.

Let $U_1,\ldots,U_b$ be nonempty blocks over disjoint intervals of the
alphabet. When using several copies of the same block, we rename the
characters of each copy so as to preserve their relative order. Let $U_b$
consist of distinct characters smaller than every character in the other
blocks. Let $\$=C_1<\cdots<C_b$ be separators smaller than all block
characters. We choose
\[
 T=U_1C_2U_2\cdots C_bU_b C_1.
\]
For $b=1$, we have $T=U_1C_1$. Thus $T$ ends in $\$$. On the circle, $C_j$
immediately precedes $U_j$ for every $j$.

\begin{lemma}\label{lem:join}
For the above construction, $|T|=\sum_{j=1}^b(1+|U_j|)$ and
\[
 r(T)=\sum_{j=1}^b c(U_j),\qquad
 r(T\R)=\sum_{j=1}^b c(U_j\R).
\]
\end{lemma}
\begin{proof}
The rows starting inside $U_j$ form an interval and yield $L(U_j)$ with
$\$$ replaced by the preceding separator. The next separator ends comparisons
just as $\$$ does. This also holds in reverse. Different block intervals have
disjoint label sets. Moreover, the $b$ separator rows have distinct labels,
one from each block.

Only the boundary between the last separator row and the first block interval
needs attention (Figure~\ref{fig:join}). If $b>1$, the row starting at $C_b$
has a label from $U_{b-1}$ in the forward direction. The next interval is
for $U_b$, so no runs merge. In reverse, the label at $C_b$ is the first
character of $U_b$. This character occurs only at the end of $U_b\R$ and
hence labels no row inside $U_b\R$. For $b=1$ all characters are distinct.
Thus both equalities hold. The length of $T$ follows from the construction.
\end{proof}

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=.765cm,y=1cm]
\foreach \u/\v/\t in {0/2/{C_1,C_2,C_3},3/4/{U_3},5/8/{U_1},9/11/{U_2}}{
 \draw[decorate,decoration={brace,amplitude=3pt},ink,semithick]
    (\u-.42,-.24)--(\v+.42,-.24) node[midway,above=3pt] {$\t$};}
\node[anchor=east] at (-.8,-.72){Forward};
\node[anchor=east] at (-.8,-1.59){Reverse};
\foreach \j/\a/\z/\shade in {0/b/c/ink,1/c/e/ink,2/e/a/ink,3/C_3/b/teal,4/a/C_1/teal,5/d/c/ink,6/C_1/d/ink,7/c/C_2/ink,8/c/c/ink,9/e/e/teal,10/e/e/teal,11/C_2/C_3/teal}{
   \node[cell,minimum width=7.65mm,fill=\shade!6] at (\j,-.72){$\mathsf{\a}$};
   \node[cell,minimum width=7.65mm,fill=\shade!6] at (\j,-1.59){$\mathsf{\z}$};}
\draw[rust,line width=1.4pt] (2.5,-.33)--(2.5,-1.98);
\node[anchor=west] at (11.75,-.72){10 runs};
\node[anchor=west] at (11.75,-1.59){11 runs};
\end{tikzpicture}
\caption{Let $U_1=\bb{ccdc}$, $U_2=\bb{eee}$, and $U_3=\bb{ab}$.
The rows starting at separators come first. The other rows are grouped by the
block of their starting position, in alphabet order. In reverse the headings
$U_j$ refer to $U_j\R$. At the highlighted boundary we have $\bb e,C_3$
in one direction and $\bb a,\bb b$ in the other.}\label{fig:join}
\end{figure}

In Figure~\ref{fig:join}, we have $r(T)=4+3+3=10$ and $r(T\R)=5+3+3=11$.
If we replaced $U_3=\bb{ab}$ by
$\bb{aa}$, we would still have $c(U_3\R)=3$. However, both labels at the
highlighted boundary after reversal would be $\bb a$, leaving only 10 runs.
This explains the condition on the last block in Lemma~\ref{lem:join}.

We can now choose the blocks to control both $|T|$ and $r(T)$.

\subsection{Attaining the maximum possible ratio}\label{sec:exact}
Each run of length $k$ in $\BWT(T)$ contains $k-1$ pairs of equal adjacent
characters. Hence $\BWT(T)$ contains $d=n-r$ such pairs.

The increase in the number of runs under reversal equals the decrease in
the number of these pairs. Thus we attain the ratio $n/r$ if and only if
$\BWT(T\R)$ contains no such pair.
By Lemma~\ref{lem:join}, each block
$U$ contributes $c(U)$ to $r$ and $d(U)=1+|U|-c(U)$ to $d$.
By Lemma~\ref{lem:bits}, we have
\[
                 c(X_q)=3\cdot 2^q,\qquad d(X_q)=(q-2)2^q+1.
\]
Since $d(X_q\R)=0$, none of these pairs remain after reversal.
In particular, $d(X_2)=1$, so each additional copy of $X_2$ increases $d$ by one.
For any $p\ge2$, a final block $U$ of $p-1$ distinct characters satisfies
$c(U)=p$ and $d(U)=d(U\R)=0$.

\begin{table}[!htbp]
\centering
\caption{Here $|T|=49$, $r(T)=39$, and $r(T\R)=49$.
All ten pairs of equal adjacent characters come from $X_3$ and $X_2$.
The last block adds three runs and no such pairs.}\label{tab:pairs}
\renewcommand{\arraystretch}{1.12}
\begin{tabular*}{.91\linewidth}{@{\extracolsep{\fill}}lrrrr@{}}
\toprule
$U$ & $1+|U|$ & $c(U)$ & $d(U)$ & $c(U\R)$\\
\midrule
$X_3$ & 33 & 24 & 9 & 33\\
$X_2$ & 13 & 12 & 1 & 13\\
$\bb{ab}$ & 3 & 3 & 0 & 3\\
\midrule
Total & 49 & 39 & 10 & 49\\
\bottomrule
\end{tabular*}
\end{table}

In Table~\ref{tab:pairs}, all ten pairs disappear upon reversal.
Thus $r(T\R)-r(T)=49-39=10$, attaining the upper bound $n-r$.
Hence $\AS(49,39)=10$.

We now supply $d$ pairs using at most $(3+o(1))n/\log n$ initial runs.
As in Table~\ref{tab:pairs}, we take as many copies of $X_q$ as possible
and use one copy of $X_2$ for each remaining pair.
Since $d(X_q)/c(X_q)\sim q/3$, choosing $q\sim\log n$ gives about
$(\log n)/3$ pairs per run. However, we may have almost $d(X_q)$ pairs
left, each costing $c(X_2)=12$ runs. To ensure that these
copies of $X_2$ contribute only $o(n/\log n)$ runs, we also require
$d(X_q)=o(n/\log n)$.

Let $q=\lfloor\log n-3\log\log n\rfloor$, $K=\lfloor d/d(X_q)\rfloor$, and
$h=d-Kd(X_q)$. Then $K$ copies of $X_q$ and $h$ copies of $X_2$ supply exactly
$d$ pairs. Since $2^q\le n/\log^3 n$, we have $h<d(X_q)=O(n/\log^2 n)$.
Thus the total number of initial runs contributed by these blocks satisfies
\[
 3K2^q+12h\le\frac{3d}{q-2}+12d(X_q)\le(3+o(1))\frac{n}{\log n},
\]
since $d\le n$ and $q\sim\log n$. Let $p=r-3K2^q-12h$.
For any fixed $\varepsilon>0$ and $r\ge(3+\varepsilon)n/\log n$, we have
$p\ge2$ for sufficiently large $n$. With the last block of length $p-1$,
we obtain a string $T$ of length $n$ with $r(T)=r$. Every run after reversal
has length one. Thus $r(T\R)=n$ and $\MS(n,r)=n/r$.

\Needspace{9\baselineskip}

\subsection{Completing the proof of Theorem~\ref{th:rev}}\label{sec:complete}
For $10\le r\le n/2$, it suffices to show that $r(T\R)=\Omega(\min\{r\log n,n\})$.
Which blocks $U_j$ should we use? A single copy of $X_q$ contributes
$3\cdot 2^q$ initial runs, so $q$ cannot exceed $\log r$. For $r\ge\sqrt n$,
we have $\log r\ge(\log n)/2$ and can use $X_q$ with
$q=\Theta(\min\{\log n,n/r\})$. For $r<\sqrt n$, we have $\log(n/r)>(\log n)/2$.
In this case a block $V\bb1$ of length $\Theta(n/r)$ yields $\Omega(\log n)$ runs
after reversal and contributes only four initial runs, including the run for its separator.

In both cases we choose the $U_j$ so that
$\sum_j c(U_j)\le r/2$ and $\sum_j d(U_j)\le n/6$. Let $e=d-\sum_j d(U_j)$.
Since $d\ge n/2$, we have $e>0$. A unary block $W=\bb a^{e+2}$ supplies the remaining $e$ pairs.
Then $L(W)=\bb a^{e+1}\$$, so $c(W)=3$ and $d(W)=e$.
A final block of $p-1$ distinct characters adds $p$ runs and no such pairs,
where $p=r-\sum_j c(U_j)-3\ge r/2-3\ge2$.
By Lemma~\ref{lem:join}, we have $|T|=n$ and $r(T)=r$.

\medskip\noindent\textit{Case $\sqrt n\le r\le n/2$.}\enspace%
Let $q=\lfloor\min\{(\log r)/2,n/r\}\rfloor$ and $K=\lfloor r/(6\cdot2^q)\rfloor$.
We use $K$ copies of $X_q$. Then $Kc(X_q)\le r/2$ and $Kd(X_q)\le rq/6\le n/6$.
Since $\log r\ge(\log n)/2$, $n/r\ge2$, and $2^q\le\sqrt r$, for sufficiently
large $n$ we have
\[
 q\ge\tfrac18\min\{\log n,n/r\},\qquad K2^q\ge r/6-2^q\ge r/12.
\]
Thus the reversed blocks contribute at least $Kq2^q=\Omega(r\min\{\log n,n/r\})$ runs.

\Needspace{7\baselineskip}
\medskip\noindent\textit{Case $10\le r<\sqrt n$.}\enspace%
Take $N=\lfloor n/(2r)\rfloor$ and
$\lfloor r/8\rfloor$ copies of $U=V\bb1$ with $P$ and $t$ as in
Lemma~\ref{lem:transfer}. By Lemma~\ref{lem:pal}, $L(U)=\bb1^{D-1}\$\bb0^{P-1}$,
so $c(U)=4$. Thus $\lfloor r/8\rfloor c(U)\le r/2$ and
$\lfloor r/8\rfloor d(U)\le rN/8\le n/16$.

Apply Lemma~\ref{lem:transfer} to a single copy $U\R\$=\bb1V\$$. Deleting the first entry of
a BWT removes at most one run, so $c(U\R)\ge r(U\R\$)\ge 2t-1$.
By Lemma~\ref{lem:join}, the copies together contribute at least
$\lfloor r/8\rfloor(2t-1)=\Omega(r\log n)$ runs after reversal, since
$\lfloor r/8\rfloor\ge r/16$ and $N\ge\sqrt n/2-1$.

Sections~\ref{sec:pal} and~\ref{sec:exact} cover $3\le r<10$ and $r>n/2$ for
large $n$, respectively. Together with Section~\ref{sec:apply}, this completes
the proof of Theorem~\ref{th:rev}.\qed

\Needspace{11\baselineskip}
\begin{proof}[Proof of Corollary~\ref{cor:add}]
Recall that $\AS(n,r)=r(\MS(n,r)-1)$. The case $r<3$ follows from
Theorem~\ref{th:rev}. For $r=n$, a string of
$n$ distinct characters attains the upper bound $n-r=0$.
For $3\le r\le 4n/\log n$, we have $n/r\ge (\log n)/4$ and $n-r=\Omega(r\log n)$.
Thus Theorem~\ref{th:rev} gives $\MS(n,r)=\Theta(\log n)$ and hence
$\AS(n,r)=\Theta(r\log n)$. For $r\ge(3+\varepsilon)n/\log n$,
the same theorem gives $\AS(n,r)=r(n/r-1)=n-r$.
Taking $\varepsilon=1$ covers the remaining range $r>4n/\log n$.

Choosing $r=\lceil4n/\log n\rceil$ gives an increase of
$n-\lceil4n/\log n\rceil$. Conversely, Theorem~\ref{th:rev} gives
$r(T)\ge r(T\R)/(C\log n)$ for some constant $C\ge1$. Thus
\[
 r(T\R)-r(T)\le r(T\R)\left(1-\frac{1}{C\log n}\right)
              \le n-\frac{n}{C\log n}. \qedhere
\]
\end{proof}

\section{Reversal over a binary alphabet}\label{sec:bin}
The earlier binary examples~\cite{ban,giu} start with a constant number of runs.
We encode $X_q$ to attain the same logarithmic ratio with $\Theta(\sqrt n)$ initial runs.

\begin{proposition}\label{prop:bin}
There exists an infinite family of binary strings $U$ such that
\[
 r(T)=\Theta(\sqrt n)\qquad\text{and}\qquad r(T\R)=\Theta(\sqrt n\log n)
\]
hold for both $T=U$ and $T=U\$$, where $n=|T|$.
\end{proposition}

\subsection{An order-preserving binary encoding}
Let $X=X_q$, $m=2^q$, and $G=m+2$. For each integer $\ell\ge0$, let $Z(\ell)=\bb0^\ell\bb1$.
We encode each character $c$ by $E(c)=Z(h(c))$, where its height $h(c)$ is defined by
\[
 h(\bb{1})=0,\quad h(\bb{0})=1,\quad h(D_i)=i+2,\quad h(\$)=2G.
\]
Each codeword ends at its first $\bb1$, so $E$ is prefix-free.
Since a larger height precedes a smaller one, $E$ preserves lexicographic order.
Let $U=\bb0^G\bb1\,E(X)\,\bb0^G$. Summing the heights $h(D_i)$ gives
$|U|=\Theta(m^2)$. On the circle, the two outer runs of zeros join to form
$\bb0^{2G}$, so $U$ is a rotation of $E(\$X)$.

In $\bb1 E(X)$, the numbers of zeros between successive $\bb1$'s are precisely
the heights in $X$. Reading these heights backward gives $(\bb1 E(X))\R=\bb1 E(X\R)$.
For instance, $\bb1 E(\bb{10})=\bb{1101}$ reverses to $\bb{1011}=\bb1 E(\bb{01})$.
Thus
$U\R=\bb0^G\bb1\,E(X\R)\,\bb0^G$ is a rotation of $E(\$X\R)$.

The order of rows starting at codeword boundaries is therefore preserved.
To account for rows starting inside codewords, we recall the following
property from~\cite[Lemma~23]{ine} (see Figure~\ref{fig:proj}).

\begin{lemma}\label{lem:proj}
For $V=X$ or $X\R$, let $H$ be obtained from $\BWT(V\$)$ by replacing
each character by its height. In $\BWT(E(\$V))$, the labels of the rows
starting with $Z(\ell)$, $0\le \ell\le 2G$, are obtained from $H$ by deleting heights below $\ell$,
mapping $\ell$ to $\bb1$, and mapping greater heights to $\bb0$.
Furthermore, $r(E(\$V))\le 2\runs(H)+1$.
\end{lemma}
\Needspace{5\baselineskip}
\begin{proof}
In lexicographic order, the rows starting at codeword boundaries have preceding
heights $H$. Removing the common prefix $Z(\ell)$ from the rows beginning
with it preserves their order and moves each starting position to the next
boundary. We reach exactly the boundaries preceded by heights at least $\ell$.
The preceding bit of the original row is $\bb1$ if and only if this height is $\ell$.

These intervals partition the BWT in decreasing order of $\ell$, including $\ell=0$.
Each run of $H$ contributes consecutive ones at exactly one height.
Thus the number of runs of ones is at most $\runs(H)$, and the number of
runs of zeros is at most one larger.
\end{proof}

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=.75cm,y=.69cm]
\node[anchor=east] at (-.9,0){$H$};
\foreach \levelidx in {2,1,0}{\node[anchor=east] at (-.9,\levelidx-3.2){$\ell=\levelidx$};}
\foreach \j/\h in {0/2,1/0,2/1,3/0,4/1,5/0,6/1,7/3,8/4,9/0,10/1,11/5,12/12}{
 \node[fill=ink!7,minimum width=7.2mm,minimum height=5.7mm] at (\j,0) {$\h$};
 \foreach \levelidx in {0,1,2}{
  \ifnum\h<\levelidx
   \node[text=rulegray] at (\j,\levelidx-3.2) {$\cdot$};
  \else
   \ifnum\h=\levelidx
    \node[draw=teal,fill=teal!9,text=teal,rounded corners=1.2pt,minimum width=5.5mm,minimum height=5mm,inner sep=0pt] at (\j,\levelidx-3.2) {$\bb1$};
   \else
    \node at (\j,\levelidx-3.2) {$\bb0$};
   \fi
  \fi}}
\end{tikzpicture}
\caption{The last three height intervals for $V=X_2\R$. Dots indicate deleted
entries, and boxes indicate equality with $\ell$. Reading across the row $\ell=2$
gives $\bb{10000}$. At $\ell=0$ all entries remain. In particular, heights
$0,1,0,1,0,1$ in columns 2 through 7 give $\bb{101010}$.}\label{fig:proj}
\end{figure}

\subsection{Lower bounds for the binary strings}
Since distinct characters have distinct heights, $\runs(H)=r(V\$)$.
By Lemmas~\ref{lem:bits} and~\ref{lem:proj}, we have $r(U)=O(m)$ and $r(U\R)=O(mq)$.
For the lower bounds, consider the interval for $\ell=0$ in Figure~\ref{fig:proj}.
No entries are deleted and both bits are mapped to themselves. Hence adjacent
distinct bits in $\BWT(V\$)$ remain adjacent and distinct in this interval.

Consider the groups in Lemma~\ref{lem:bits} with $s$ initial bits followed by a
delimiter or $\$$. For $V=X$, each of the $2^{q-1}$ groups with $s=q-1$ contains
a change of bit. For $V=X\R$, each of the $2^s$ groups contains $2^{q-s}-1$
changes. Summing over the disjoint groups, we obtain
\[
 \sum_{s=1}^{q-1}2^s(2^{q-s}-1)
 =\sum_{s=1}^{q-1}(m-2^s)=(q-2)m+2.
\]
Consequently $r(U)=\Theta(m)$ and $r(U\R)=\Theta(mq)$. Since
$|U|=\Theta(m^2)$ and $q=\log m$, this proves the case $T=U$ of
Proposition~\ref{prop:bin}.

\subsection{Adding the end-marker}
For $Y=U$ or $U\R$, the two outer runs of $G=m+2$ zeros join on the circle.
Each internal run of zeros has length at most $m+1$.

In $Y$, the rows starting in the final $G$ zeros come first. They begin with
$2G,2G-1,\ldots,G+1$ zeros, in this order, and their labels form $\bb1\bb0^{G-1}$.
In $Y\$$, the first $G+1$ rows begin with $\bb0^j\$$ for $j=0,\ldots,G$ in
this order. Their labels form $\bb0^G\bb1$.

The other rows retain their order. Consider two such rows starting at $i<j$.
When the latter reaches the final $G$ zeros, the former is past position one
and has yet to reach these zeros. Its next $G$ characters include a $\bb1$, so
the comparison ends before $\$$. Among these rows, the one starting at position
one comes first and only its label changes, from $\bb0$ to $\$$.
Thus for some nonempty $L$,
\[
 \BWT(Y)=\bb{1}\bb{0}^G L,\qquad \BWT(Y\$)=\bb{0}^G\bb{1}\$L.
\]
Adding $\$$ increases the number of runs by two if $L$ starts with $\bb0$
and by one otherwise. Since $|U\$|=|U|+1=\Theta(m^2)$ and
$r((U\$)\R)=r(U\R\$)$, this proves Proposition~\ref{prop:bin} for $T=U\$$.\qed

For $q=3$, we have $G=10$, $|U|=109$, and $|U\$|=110$. Reversal increases
the number of runs from $42$ to $50$ for $U$ and from $44$ to $51$ for $U\$$.
For $q=10$, the lengths are $544{,}261$ and $544{,}262$, respectively.
The corresponding increases are from $5{,}122$ to $13{,}314$ and from
$5{,}124$ to $13{,}315$.

\Needspace{10\baselineskip}
\section{Conclusions and future work}\label{sec:conclusions}
We have obtained tight bounds on the multiplicative and additive sensitivities
of the number of BWT runs under reversal for every feasible pair $(n,r)$ over
unrestricted alphabets. Both $r(T\R)=O(r(T)\log n)$ and $r(U\$)=O(\chi(U\$)\log n)$
follow from our bound on the number of BWT runs in terms of the number of
marked positions (Proposition~\ref{prop:upper}).

In Proposition~\ref{prop:bin}, we constructed an infinite family of binary strings
with $r(T)=\Theta(\sqrt n)$ for which reversal increases the number of BWT runs by
a factor of $\Theta(\log n)$. For these strings, a single edit can increase the
number of runs by at most a constant factor~\cite{ine}. It remains to determine
both sensitivities under reversal over a binary alphabet for every feasible
pair $(n,r)$.

Another question concerns the smallest initial number of runs for which
all runs after reversal can have length one. Over unrestricted alphabets,
Theorem~\ref{th:rev} shows that this minimum is $\Theta(n/\log n)$.
Can the constant $3$ in the sufficient condition
$r\ge(3+\varepsilon)n/\log n$ be reduced?

\section*{Use of AI}
\addcontentsline{toc}{section}{Use of AI}
The author proposed studying the sensitivity of BWT runs under reversal
and guided the investigation. OpenAI's ChatGPT derived the bounds and
developed the proofs and constructions without human input on proof strategies
or techniques. The author also used ChatGPT to prepare and revise the
manuscript and to formalize the proofs.

All numbered results were verified in Lean~4, with the asymptotic bounds expressed
as explicit integer inequalities. The Lean proof of Lemma~\ref{lem:transfer}
uses Lemmas~\ref{lem:alternate} and~\ref{lem:choose} in Appendix~\ref{app:direct}.

\phantomsection

\clearpage
\begin{appendices}
\setcounter{lemma}{0}\renewcommand{\thelemma}{A.\arabic{lemma}}
\setcounter{figure}{0}\renewcommand{\thefigure}{A.\arabic{figure}}
\setcounter{table}{0}\renewcommand{\thetable}{A.\arabic{table}}
\setcounter{equation}{0}\renewcommand{\theequation}{A.\arabic{equation}}
\renewcommand{\theHlemma}{app.\arabic{lemma}}
\renewcommand{\theHfigure}{app.\arabic{figure}}
\renewcommand{\theHtable}{app.\arabic{table}}
\renewcommand{\theHequation}{app.\arabic{equation}}

\section{\texorpdfstring{}{Appendix \thesection. }Direct proof of Lemma~\ref{lem:transfer}}\label{app:direct}
We use $V$, $D$, $y_i$ and $X=V\bb1\$$ from Section~\ref{sec:bit}. We first allow any
$P$ as in that section. In Section~\ref{sec:records} we impose additional conditions on $P$.

\subsection{Locating the suffixes of the palindrome}\label{sec:gaps}
We adapt the running-minimum argument of~\cite[Section~3.3, Eq.~(7)]{ine}.
Introduce a character $\#$ with $\$<\#<\bb0$, and let
\[
 Q_1=\#,\qquad Q_i=V[N-i..N-2]\#\qquad (2\le i<N).
\]
Let $p_i$ be the number of rows of $X$ smaller than $Q_i$. Thus $p_i$ identifies
a gap in the sorted rows of $X$. We have $Q_i<Q_j$ whenever $p_i<p_j$.
Different $Q_i$'s may belong to the same gap.

By Lemma~\ref{lem:pal}, the row starting at $N-i$ in $X$ has rank $y_i$.
It shares the first $i-1$ bits of $Q_i$ and then has $\bb1$ in place of $\#$.
The following lemma locates the gap of $Q_i$ relative to this row.

\begin{lemma}\label{lem:gap}
For $1\le i<N$, the difference $d_i=1+y_i-p_i$ satisfies
\begin{equation}\label{eq:gap}
             d_i=\min_{1\le h\le i} y_h.
\end{equation}
\end{lemma}
\begin{proof}
Let $L=\BWT(X)$. Only the row starting with $\$$ precedes $\#$, so $p_1=1$
and $d_1=P$. For $1\le i\le N-2$, let $a=L[1+y_i]$. Then $Q_{i+1}=aQ_i$.
Let $C_a$ denote the number of characters in $L$ smaller than $a$, and let
$g_a(x)$ denote the number of occurrences of $a$ in $L[1..x]$. $\lf$ maps the rows labeled $a$ among the first $p_i$ rows precisely to
the rows starting with $a$ that are smaller than $aQ_i$. Thus
\[
 1+y_{i+1}=C_a+g_a(1+y_i),\qquad p_{i+1}=C_a+g_a(p_i).
\]
By subtraction, $d_{i+1}$ is the number of occurrences of $a$ in
$L[p_i+1..1+y_i]$. If $y_i<D$, then all $d_i$ characters are $\bb1$ and
$y_{i+1}=y_i+P$. If $y_i>D$, then there are $\min\{d_i,y_i-D\}$ zeros and
$y_{i+1}=y_i-D$. We have $y_i=D$ only for $i=N-1$.
Thus $d_{i+1}=\min\{d_i,y_{i+1}\}$, proving~\eqref{eq:gap}.
\end{proof}

For $2\le i\le N-2$, the suffix of $V$ in $Q_i$ is preceded in $V$ by
$V[N-i-1]=L[1+y_i]$. We call this character the label of $Q_i$.
By Lemma~\ref{lem:pal}, the label is $\bb0$ if $y_i>D$ and $\bb1$ if $y_i<D$.

\begin{table}[!htbp]
\centering
\caption{Selected indices for $N=34$ and $P=13$ in Figure~\ref{fig:rows}.
New minima of $y_i$ are in bold. The three suffixes of $V$ in
Figure~\ref{fig:pal} correspond to $i=7,12,20$.}\label{tab:gaps}
\renewcommand{\arraystretch}{1.14}
\begin{tabular*}{.99\linewidth}{@{\extracolsep{\fill}}l*{14}{c}@{}}
\toprule
$i$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 20 & 21\\
\midrule
$y_i$ & \hl{13} & 26 & \hl5 & 18 & 31 & 10 & 23 & \hl2 & 15 & 28 & 7 & 20 & 22 & \hl1\\
$d_i$ & 13 & 13 & 5 & 5 & 5 & 5 & 5 & 2 & 2 & 2 & 2 & 2 & 2 & 1\\
$p_i$ & 1 & 14 & 1 & 14 & 27 & 6 & 19 & 1 & 14 & 27 & 6 & 19 & 21 & 1\\
Label & -- & $\bb0$ & $\bb1$ & $\bb1$ & $\bb0$ & $\bb1$ & $\bb0$ & $\bb1$ &
$\bb1$ & $\bb0$ & $\bb1$ & $\bb1$ & $\bb0$ & $\bb1$\\
\bottomrule
\end{tabular*}
\end{table}

For example, $p_2=14$ and $1+y_2=27$. The interval
$L[15..27]=\bb1^7\$\bb0^5$ contains five occurrences of $L[27]=\bb0$.
Thus $d_i$ decreases from $d_2=13$ to $d_3=5$.

\paragraph{From gaps to runs.}
Suppose a circular string contains $V$ followed by
a character smaller than $\bb0$. The rows starting at these suffixes have the
same labels and relative order as $Q_2,\ldots,Q_{N-2}$. At the first
mismatch, we compare two distinct bits or $\#$ and a bit. Replacing $\#$
by the character following $V$ therefore does not change the result.

The gaps of $Q_7,Q_{12},Q_{20}$ in Table~\ref{tab:gaps} are $19,19,21$.
Hence the gaps alone show that $Q_{12}<Q_{20}$. For the first two strings
we compare $Q_7=\bb{101101}\#$ and $Q_{12}=\bb{10110101101}\#$ directly.
Thus $Q_7<Q_{12}<Q_{20}$, with labels $\bb{010}$ as in Figure~\ref{fig:pal}(b).
For $N=115$ and $P=24$ in Figure~\ref{fig:records}, the three distinct
gaps $73<86<88$ suffice to order the rows with labels $\bb{010}$.

\subsection{From record minima to alternating labels}\label{sec:records}
By Lemma~\ref{lem:gap}, $d_i$ changes only when $y_i$ reaches a new minimum.
Just before each such record after the first, we find a row labeled $\bb0$.
We seek a row labeled $\bb1$ between each pair of successive such rows in
lexicographic order. In Figure~\ref{fig:records} the intervening row occurs
much later in index order.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}
\node at (3.15,.35) {\dg{(a) Index order}};
\node at (11.05,.35) {\dg{(b) Increasing gap order}};
\begin{scope}[x=.279cm,y=.024cm,shift={(0,-126)}]
\foreach \v in {0,50,100}{
  \draw[rulegray!30] (0,\v)--(24.55,\v);
  \node[anchor=east,font=\footnotesize] at (-.25,\v) {$\v$};}
\draw[axis] (0,-2)--(0,124) node[left] {$y_i$};
\draw[axis] (0,0)--(25.8,0) node[right] {$i$};
\draw[teal,very thick] (1,24)--(5,24)--(5,5)--(24,5)--(24,1);
\foreach \i in {1,...,24}{
  \pgfmathtruncatemacro{\res}{mod(24*\i,115)}
  \fill[ink] (\i,\res) circle[radius=1.4pt];}
\foreach \i/\v in {1/24,5/5,24/1}{
 \fill[teal] (\i,\v) circle[radius=2.55pt];
 \node[anchor=north,font=\footnotesize] at (\i,-3) {$\i$};}
\foreach \i/\v in {4/96,23/92}{
 \draw[rust,thick] (\i,\v) circle[radius=3.3pt];}
\node[font=\footnotesize,above right,text=teal] at (1,24) {$24$};
\node[font=\footnotesize,above right,text=teal] at (5,5) {$5$};
\node[font=\footnotesize,above left,text=teal] at (24,1) {$1$};
\end{scope}
\draw[rulegray!45] (8,.48)--(8,-3.43);
\foreach \y/\title in {-.29/i,-.91/y_i,-1.53/d_i,-2.15/p_i,-2.94/\text{Label}}{
 \node[anchor=east] at (9.58,\y) {$\title$};}
\foreach \x/\i/\v/\d/\p/\l in {10.15/4/96/24/73/0,11.73/109/86/1/86/1,13.31/23/92/5/88/0}{
 \node at (\x,-.29){$\i$};
 \node at (\x,-.91){$\v$};
 \node at (\x,-1.53){$\d$};
 \node[font=\bfseries\small,text=ink] at (\x,-2.15){\p};
 \node[pt,key] at (\x,-2.94){$\bb{\l}$};}
\foreach \x in {10.94,12.52}\node at (\x,-2.15){$<$};
\draw[rulegray!65] (8.66,-.6)--(13.88,-.6);
\end{tikzpicture}
\caption{For $N=115$ and $P=24$, the staircase shows $d_i$ for
$1\le i\le24$. The circled points immediately precede the records at 5 and 24.
In (b), the gaps $73<86<88$ in the rows of $X$ give $Q_4<Q_{109}<Q_{23}$.
The corresponding rows of $\bb1V\$$ have ranks $72,87,88$ starting from zero. Their labels
$\bb{010}$ force three distinct runs even though the rows need not be consecutive.}\label{fig:records}
\end{figure}

To see why we choose $i=109$ in Figure~\ref{fig:records}(b), consider the
minimum at index 5. We use the two indices $5-1=4$ and $115-5-1=109$.
Their residues $96=91+5$ and $86=91-5$ lie on opposite sides of $D=91$,
so the labels differ. We still need to show that the gaps occur in the desired order.

\paragraph{A sufficient condition on successive minima.}
Suppose the minimum drops
from $R_j$ to $R_{j+1}$ at index $k_{j+1}$. At $i=k_{j+1}-1$ we have
$d_i=R_j$ and $y_i=D+R_{j+1}$. By~\eqref{eq:gap}, the gap $p_i$ therefore
lies $R_j-R_{j+1}$ places to the left of $D+1$.
In Lemma~\ref{lem:alternate} we find a row labeled $\bb1$ whose gap lies
at most $2R_{j+1}$ places to the left of $D+1$. To place this gap to the
right of the first one, it suffices that $R_j>3R_{j+1}$.

We use the stronger condition $R_j>4R_{j+1}$. The recurrence
\[
 (k_0,R_0)=(0,N),\quad (k_1,R_1)=(1,P),\quad
 (k_{j+1},R_{j+1})=5(k_j,R_j)-(k_{j-1},R_{j-1})
\]
would yield $R_j=\alpha^j N$ for $P=\alpha N$, where $\alpha=(5-\sqrt{21})/2<1/4$.
In Lemma~\ref{lem:choose}, we approximate $\alpha N$ by an integer coprime to $N$.
We first assume that for some integer $t\ge1$,
\begin{equation}\label{eq:sep}
  k_{t+1}<N/2,\qquad R_j>4R_{j+1}>0\quad(0\le j\le t).
\end{equation}
Since $R_j\equiv k_jP\pmod N$, we have $y_{k_j}=R_j$ for $1\le j\le t+1$.
We must still rule out smaller residues between successive indices.

\begin{lemma}\label{lem:records}
Under~\eqref{eq:sep}, $d_i=R_j$ whenever $k_j\le i<k_{j+1}$ and $1\le j\le t$.
\end{lemma}
\begin{proof}
Let $A=(k_j,R_j)$ and $B=(k_{j+1},R_{j+1})$. Every integer pair
$(u,v)$ with $v\equiv uP\pmod N$ is an integer combination of $A$ and $B$.
Indeed, this holds for the initial pair since
\[
            (u,v)=u(1,P)+\frac{v-uP}{N}(0,N).
\]
Each step replaces a pair $A',B'$ by $B',5B'-A'$. This operation can be
reversed using integer coefficients, proving the claim for $A,B$.

We show that no such pair satisfies both $0<u<k_{j+1}$ and $0<v<R_j$.
If both coefficients are nonnegative, a positive coefficient of $B$ implies
$u\ge k_{j+1}$, and a positive coefficient of $A$ implies $v\ge R_j$. If both are nonpositive,
then $u\le0$. Now let $x,y$ be positive integers.

If $xA-yB$ has $u>0$,
then $x>y$ as $k_j<k_{j+1}$, and hence $v>R_j$. If $-xA+yB$ has $v>0$,
then $y>x$ as $R_j>R_{j+1}$, and hence $u>k_{j+1}$.

Thus no $y_i$ with
$1\le i<k_{j+1}$ is smaller than $R_j$. Now apply Lemma~\ref{lem:gap}.
\end{proof}

For $N=115$ and $P=24$ in Figure~\ref{fig:records}, by the recurrence we have
$(k_1,k_2,k_3)=(1,5,24)$ and $(R_1,R_2,R_3)=(24,5,1)$.
Thus~\eqref{eq:sep} holds for $t=2$. The gaps $p_4,p_{109},p_{23}$ lie
$19,6,4$ places to the left of $D+1=92$, respectively.

The next lemma shows how to find a row labeled $\bb1$ between each pair of
successive selected rows labeled $\bb0$. The argument applies to any character
smaller than $\bb0$ following $V$, as required by Lemma~\ref{lem:transfer}.

\begin{lemma}\label{lem:alternate}
Under~\eqref{eq:sep}, every circular string containing $V$ followed by a
character smaller than $\bb0$ has at least $2t-1$ BWT runs.
\end{lemma}
\begin{proof}
For $1\le j\le t$, let $i_j=k_{j+1}-1$. Since $y_{i_j}=D+R_{j+1}$,
the label is $\bb0$. By Lemmas~\ref{lem:gap} and~\ref{lem:records},
\[
                  p_{i_j}=D+1-(R_j-R_{j+1}).
\]
For $j<t$, consider $h=N-k_{j+1}-1$. This choice reflects the residue about
$D$, since $y_h=D-R_{j+1}$. Its label is $\bb1$. As $h\ge k_{j+1}$,
we have $1\le d_h\le R_{j+1}$. By~\eqref{eq:gap}, this locates $p_h$ in the
interval $[D+1-2R_{j+1},D-R_{j+1}]$. Condition~\eqref{eq:sep} places the
two gaps with label $\bb0$ strictly on opposite sides of this interval. Hence
\[
 p_{i_j}<D+1-2R_{j+1}\le p_h<D+1-R_{j+1}<p_{i_{j+1}}.
\]
All selected indices lie in $[2,N-2]$ since $k_2=5$ and $k_{t+1}<N/2$.
Hence the $t$ rows labeled $\bb0$ alternate with $t-1$ rows labeled $\bb1$
in increasing gap order. The observation in Section~\ref{sec:gaps} concludes
the proof.
\end{proof}

\subsection{Choosing the parameter for every length}
It remains to guarantee~\eqref{eq:sep} for $t=\lfloor(\log N)/32\rfloor$.
We adapt the approximation argument of~\cite[Appendix~B, Claim~B.1]{ine} to
the recurrence in Section~\ref{sec:records}.
Recall that $\alpha=(5-\sqrt{21})/2$ is the smaller root of $x^2-5x+1=0$.
We show that replacing $\alpha N$ by a nearby integer $P$ coprime to $N$,
as required by Lemma~\ref{lem:pal}, preserves the desired inequalities.

\begin{lemma}\label{lem:choose}
For every sufficiently large $N$, some integer $1<P<N/2$ coprime to $N$
satisfies~\eqref{eq:sep} for $t=\lfloor(\log N)/32\rfloor$.
\end{lemma}
\begin{proof}
If $N$ has $w$ distinct prime divisors then $w!\le N$, so $w=o(\log N)$.
By inclusion--exclusion, any $H=\lfloor N^{2/3}\rfloor$ consecutive integers
contain at least
\[
 H\prod_{p\mid N,\ p\ {\rm prime}}(1-1/p)-2^w
 \ \ge\ H2^{-w}-2^w>0
\]
integers coprime to $N$. Choose such a $P$ within $H+1$ of $\alpha N$.
Then $1<P<N/2$ for large $N$.

Since $\alpha^2=5\alpha-1$, the errors $R_j-\alpha^jN$ satisfy the same recurrence
as $k_j$, with initial values $0$ and $P-\alpha N$. Hence
$R_j-\alpha^jN=k_j(P-\alpha N)$. For $1\le j\le t+1$, we have $k_j\le5^{j-1}$ and thus
\[
 \frac{|R_j-\alpha^jN|}{\alpha^j N}
 \le \frac{5^{j-1}(H+1)}{\alpha^j N}
 =O\!\left((5/\alpha)^tN^{-1/3}\right)
 =O\!\left(N^{5/32-1/3}\right)=o(1),
\]
since $5/\alpha<32$. Thus $R_{j+1}/R_j$ tends to $\alpha<1/4$ uniformly
for $0\le j\le t$. Also $k_{t+1}\le5^t<N/2$ for large $N$. This proves~\eqref{eq:sep}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:transfer}]
For each sufficiently large $N$, choose $P$ as in Lemma~\ref{lem:choose}.
Then $P<N/4$ by~\eqref{eq:sep}, and Lemma~\ref{lem:alternate}
gives the desired lower bound of $2t-1$ runs.
\end{proof}
\end{appendices}
\end{document}